\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,top=1in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[bookmarksopen=true,hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp order bounds for pole-preserving phase-type approximation},
  pdfsubject={Probability theory and positive realization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Law}{\mathcal L}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Real}{\operatorname{Re}}
\allowdisplaybreaks[2]
\title{\vspace{-1.7em}Sharp order bounds for pole-preserving\\phase-type approximation}
\hypersetup{pdfauthor={PeiFeng Zeng}}
\author{PeiFeng Zeng\quad\small\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}}
\date{}
\begin{document}
\maketitle
\vspace{-3.1em}
\begin{abstract}
Let a phase-type law have a strictly positive normalized representation of
order $m$ and reduced survival-transform denominator of degree $d$. Fix
$n\ge m$ with $n>d$. We ask when every list of $\ell$ integrable real
observations can be matched exactly, together with the first $p$ right
derivatives of survival at zero, by a nearby strict law of algebraic degree
$n$ retaining all the original poles with multiplicity. The exact condition is
$n\ge\max\{d+\ell+1,p+\ell+2\}$. Proximity may be arbitrarily tight in total
variation. The two obstructions already occur for bounded observations.
We give an elementary construction for $d=m$ and a separate argument using
movable hidden modes for $d<m$. Lean 4 verifies the necessity argument in
general and the equivalence for strict full-degree targets.
\end{abstract}

\section{The order question}

Suppose that a lifetime model fits several observations exactly. How much
can its minimal number of phases change without changing those observations?
We require more than finite agreement: every original pole must remain a
pole, with at least its original multiplicity. This restriction separates the
number of available new poles from the number of coefficients free after
matching derivatives at zero. The two counts give different obstructions.

A \emph{strict} representation of order $m\ge1$ consists of a real row $a$
and a real $m\times m$ matrix $T$ satisfying
\[
 a>0,\quad a\one=1,\quad T_{ij}>0\ (i\ne j),\quad T\one<0.
\]
Here inequalities on vectors are componentwise. Its lifetime $X$ has
survival $S_X(t)=a e^{tT}\one$ for $t\ge0$. The spectrum of $T$ lies in the
open left half-plane by the row sums and the Gershgorin discs. Write
\begin{equation}\label{eq:transform}
 H_X(z)=\int_0^\infty e^{-zt} S_X(t)\dd t
 =a(zI-T)^{-1}\one=\frac{P(z)}{D(z)},\qquad z\ge0,
\end{equation}
where $P,D\in\R[z]$ are coprime and $D$ is monic. Write $d=\deg D$.
Since $H_X(z)\sim 1/z$, $P$ is monic of degree $d-1$. The ordinary
Laplace transform $1-zH_X(z)$ has the same reduced denominator since
$D(0)\ne0$. Thus $d$ is the algebraic degree. Any phase-type (PH)
representation, even a non-strict one, has at least $d$ states by the
adjugate formula. We call a representation \emph{full-degree} if equality
holds. We do not assume the converse implication from minimal PH order to
full degree.

\paragraph{Relation to earlier questions.}
Johnson and Taaffe~\cite{JT} studied matching ordinary moments by mixtures
of Erlang laws of a common order. Fackrell, He, Taylor and Zhang~\cite{FHTZ}
studied attainable algebraic degrees as the initial vector varies for a
fixed generator. Liu, Yao and Zhang~\cite{LYZ} ask when a given distribution
admits a PH representation of order equal to its algebraic degree. The
PH characterization theorem and its constructive proof~\cite{OC,HT}
address existence of \emph{some} finite Markovian realization. Here the law
changes and the number of phases is prescribed. The observations need not
be moments or transform values, and the new reduced denominator must
contain the old one. We construct a Markovian realization in the
specified dimension, rather than deducing membership of the PH class from
positivity of a candidate density.

\newpage
\begin{theorem}\label{th:main}
Let $X$ be given by a strict representation of order $m$ as above. Let
$p,\ell\ge0$ be integers, $n\ge m$ and $n>d$. The following are equivalent.
\begin{enumerate}
\item For every $f_1,\ldots,f_\ell:\R_+\to\R$ measurable with
$\E|f_j(X)|<\infty$, and every $\varepsilon>0$, there is a strict
full-degree representation of order $n$ of a law $Y$ such that, writing
$H_Y=N/Q$ in reduced form with $Q$ monic,
\begin{align*}
 D&\mid Q, & \TV(\Law(X),\Law(Y))&<\varepsilon,\\
 S_Y^{(i)}(0+)&=S_X^{(i)}(0+) &&(1\le i\le p),\\
 \E f_j(Y)&=\E f_j(X),\quad \E|f_j(Y)|<\infty &&(1\le j\le\ell).
\end{align*}
\item The same assertion holds without the total variation requirement.
\item The order satisfies
\begin{equation}\label{eq:bound}
 n\ge \max\{d+\ell+1,\ p+\ell+2\}.
\end{equation}
\end{enumerate}
In particular $Y$ has minimal PH order exactly $n$ and differs from $X$.
\end{theorem}

Here $\TV(\mu,\nu)=\sup_A|\mu(A)-\nu(A)|$ over Borel sets. Functions may be
specified on the completed probability space: the strict laws have positive
densities on $[0,\infty)$, so their null sets there agree. The order $n$ is
fixed before the functions are specified. The approximant can depend on all
of them. The bound is not necessary for each individual list: for instance,
adding a constant observation places no new restriction. We make no claim
about candidate orders below the supplied order $m$.

\begin{example}\label{ex:exp}
For a unit exponential target, one observation and no derivative constraints,
the threshold is three. For the particular observation $f(t)=t$, consider
\[
 H_Y(z)=\frac{1}{z+1}+u\frac{z}{(z+1)(z+2)(z+3)}.
\]
The mean is unchanged because the increment vanishes at zero. All three
poles survive for small nonzero $u$. The construction in Section~\ref{sec:real}
realizes this increment strictly with three states. No full-degree two-state
representation can match this observation while retaining the old pole: the residual
numerator would be constant and vanish at zero.
\end{example}

\section{Two independent obstructions}\label{sec:lower}

Write $Q=DF$, $k=n-d>0$ and $R=N-PF$. Since $(N,Q)=1$, $F$ cannot divide
$N$, so $R\ne0$. At infinity the coefficient of $z^{-i-1}$ in $H_X$ is
$aT^i\one=S_X^{(i)}(0+)$. This follows by expanding the resolvent in a
geometric series; the same holds for $Y$. Equal normalization supplies the
zeroth term. As $H_Y-H_X=R/(DF)$, the jet condition is exactly
\begin{equation}\label{eq:jet}
 \deg R+p+2\le n.
\end{equation}
For $x>0$ the bounded function $g_x(t)=(1-e^{-xt})/x$ on $t\ge0$ satisfies
$\E g_x(X)=H_X(x)$ by integration over $0\le s<X$. We may set $g_x=0$ on
the negative half-line. Matching $g_x$ at $\ell$ distinct positive points
forces $R$ to vanish at all of them. Hence $\deg R\ge\ell$, giving the
second bound in~\eqref{eq:bound}.

For the first bound choose $d+\ell$ distinct positive nodes $x_i$. Let $L_i$
be their Lagrange cardinal polynomials. Take as the $\ell$ observations the
coefficients of $z^d,\ldots,z^{d+\ell-1}$ in the polynomial
\[
 \sum_{i=1}^{d+\ell} D(x_i)g_{x_i}(t)L_i(z).
\]
Under $X$ the expected polynomial is $P$. Under any matching $Y$ it must
therefore have degree below $d$; call it $B$. At each node,
$B(x_i)=D(x_i)H_Y(x_i)=N(x_i)/F(x_i)$. Thus $N-BF$ has degree below $n$
and has $d+\ell$ distinct zeros. If $n\le d+\ell$, this forces $N=BF$,
contrary to coprimality. For $\ell=0$ the first bound is already the
hypothesis $n>d$, and~\eqref{eq:jet} gives the second. This proves
$(2)\Rightarrow(3)$ without requiring the same $Y$ for the two lists.

\section{An elementary proof for full-degree targets}\label{sec:real}

We first prove sufficiency when $m=d$. This argument explains the formal
proof and gives the additional freedom to put every new pole arbitrarily
far to the left on the real axis. A matrix $T$ is called cyclic here if
$\one,T\one,\ldots,T^{m-1}\one$ form a basis. Full degree implies cyclicity:
restriction to the span of the orbit would otherwise give a smaller linear
realization, contradicting the reduced denominator degree.

\begin{lemma}\label{lem:split}
For a strict cyclic representation there is a real $L$ such that, for
every finite set $A\subset(-\infty,L)$, there is a strict cyclic
representation of the same law with characteristic polynomial
$\det(zI-T)\prod_{x\in A}(z-x)$.
\end{lemma}
\begin{proof}
Take $L=\min_i T_{ii}$. Duplicate coordinate $i$, using the mean and
half-difference of the two copies as the old coordinate and a new scalar.
In these coordinates the all-ones vector is $(\one,0)$ and the row is
$(a,0)$. For $x<L$ use the operator
\[
 (y,r)\longmapsto (Ty,\,u w y+xr),
\]
where $wT^j\one=0$ for $0\le j<m-1$ and $wT^{m-1}\one=1$.
At $u=0$ the two new diagonal entries are $(T_{ii}+x)/2>x$, and the two
cross entries are $(T_{ii}-x)/2>0$. Incoming entries and the initial mass
at $i$ are halved, outgoing entries and row sums are copied, and all
other diagonals exceed $x$. Thus small nonzero $u$ retains strictness and
the diagonal bound. Projection to the old coordinates preserves all scalar
coefficients. The new scalar coordinate is zero on the first $m$ orbit
vectors and is $u$ on the next one, proving cyclicity. The determinant
factor is immediate from the block form. Insert the nodes in decreasing
order, so the new diagonal bound suffices at every step.
\end{proof}

\begin{lemma}\label{lem:row}
Suppose a strict cyclic order-$n$ realization has characteristic polynomial
$Q$ and survival transform $B/Q$, possibly unreduced. For any real polynomial
$R$ of degree at most $n-2$, all sufficiently small real $u$ of either sign
admit a strict realization of $(B+uR)/Q$ at this order.
\end{lemma}
\begin{proof}
Vary the initial row only. The linear map sending a row $w$ to
$w\operatorname{adj}(zI-T)\one$ is injective: its kernel annihilates the
orbit of $\one$. Both spaces have dimension $n$, so choose $w$ for $R$.
The coefficient of $z^{n-1}$ gives $w\one=0$. The perturbed row $a+uw$
still sums to one and stays positive for small $|u|$.
\end{proof}

For any such line of transforms the probability laws vary affinely.
Indeed, a convex combination of the endpoints has the interpolated transform,
which determines the law. For opposite parameters $\pm b$ with $b>0$ the
midpoint law is $\mu=\Law(X)$. Both endpoint laws are dominated by $2\mu$.
Thus every $\mu$-integrable observation is integrable at the endpoints and
its expectation is affine along the segment. This also gives a total
variation bound $|u|/b$ by interpolation with the midpoint. In particular,
the slope vector of the $\ell$ expectations is well defined by a transform
direction, independently of the realization chosen. Slopes scale linearly.
For additivity, the line with direction $A+B$ is the equal mixture of the
lines with directions $A$ and $B$ at parameter $2u$, whenever all three
are realized near zero.

\begin{lemma}\label{lem:columns}
For an infinite set $S$, a map $v:S\to\R^r$ and $k>r$, one can choose
$k$ distinct indices and a linear dependence among their vectors in which
every coefficient is nonzero.
\end{lemma}
\begin{proof}
Choose a smallest finite family of indices whose vectors span a space
containing infinitely many indexed vectors. Such a family exists by finite
dimension and is independent. Write $b$ for its size. Each deletion leaves
only finitely many indices in the smaller span. Choose $k-b-1$ further
indices with vectors in the original span. Choose one more unused index
whose vector lies in that span but outside every deletion span.
The last vector has all coordinates
nonzero in the chosen basis. Give it weight $t$ and the other new vectors
weight one. Only finitely many values of $t$ are zero or cause some
coordinate of the weighted sum to vanish. Cancel that sum using the basis.
The argument includes the empty basis if infinitely many vectors are zero.
\end{proof}

\begin{proof}[Proof of sufficiency when $m=d$]
Put $k=n-d$ and $h=k-\ell-1\ge0$. For each $x<L$ not a root of $D$, use
Lemmas~\ref{lem:split} and~\ref{lem:row} with a single new pole to realize
the direction $1/[D(z)(z-x)]$. Append to its $\ell$ expectation slopes the
$h$ entries $x^j$ for $0\le j<h$. By Lemma~\ref{lem:columns} these
$k-1$ rows admit $k$ distinct nodes $x_i$ and nonzero real weights $c_i$
annihilating every row. Set
\begin{equation}\label{eq:res}
 F(z)=\prod_{i=1}^k(z-x_i),\qquad
 R(z)=\sum_{i=1}^k c_i\prod_{j\ne i}(z-x_j),\qquad
 \Delta H(z)=\frac{R(z)}{D(z)F(z)}.
\end{equation}
Each summand, and each partial sum, has numerator degree at most $k-1\le n-2$
over $DF$. Thus all required lines exist by the same two lemmas with the
whole set of poles. Additivity gives zero observation slopes for $\Delta H$.
The last $h$ rows make $R/F=\sum_i c_i/(z-x_i)=O(z^{-h-1})$, so
$\deg R\le k-h-1=\ell$. Hence~\eqref{eq:jet} follows from~\eqref{eq:bound}.

At each $x_i$, $R(x_i)=c_iF'(x_i)\ne0$. At every root of $D$ the product
$PF$ is nonzero. Consequently $PF+uR$ is coprime to $DF$ for all sufficiently
small nonzero real $u$, including when $D$ has multiple roots. Taking $u$
still smaller gives the required total variation bound. This proves (1).
\end{proof}

\section{Strict targets with redundant states}\label{sec:hidden}

We now allow $d<m$, including $n=m$. Lifting the given matrix introduces only
$n-m$ additional characteristic roots, counted with multiplicity.
We must also use the $m-d$ cancelled modes, which may
be nonreal. Nor can one simply vary the initial row: when $T\one=-\one$,
every normalized row gives exactly the same survival function.

Let $\rho$ be the spectral abscissa of $T$. Adding a sufficiently large
scalar multiple of $I$ gives an entrywise positive matrix. By the
Perron--Frobenius theorem, $\rho<0$ is real, simple and strictly to the
right of all other eigenvalues. Its spectral projection is a positive
matrix, so it is an actual simple pole of $H_X$. These observations apply
to every strict representation of this law. Write
$\Omega=\{\lambda\in\C:\Real\lambda<\rho\}$.

\newpage
\begin{lemma}\label{lem:movable}
There is a nonempty open family of $k=n-d$ distinct labelled roots in
$\Omega$, disjoint from the roots of $D$ and closed under conjugation,
with the following property. For each tuple, put
$F(z)=\prod_i(z-\lambda_i)$. For every sufficiently small real polynomial
$A$ of degree at most $n-2$, the fraction $(PF+A)/(DF)$ has a strict
order-$n$ realization with characteristic polynomial $DF$. Openness is in
all $k$ real parameters: one per real root and two per conjugate pair,
with fixed pairing.
\end{lemma}
\begin{proof}
\emph{Lift and isolate the observable part.}
First obtain a strict realization of size $n$ without requiring cyclicity.
Partition the $n$ coordinates into $m$ nonempty groups. Let $J$ copy old
coordinates to their groups and $K$ take group means, so $KJ=I$. With
$\xi<\min_i T_{ii}$ set
\[
 B=JTK+\xi(I-JK),\qquad u=aK,\qquad v=\one_n.
\]
For distinct positions in groups $i,j$ the entry of $B$ is
$(T_{ij}-\xi\mathbf{1}_{i=j})$ divided by the size of group $j$, hence
positive. We have $Bv=JT\one<0$, $u>0$ and $uv=1$. Since $BJ=JT$ and
$v=J\one$, $u(zI-B)^{-1}v=H_X(z)$.

Let $V$ be the span of $B^jv$ for $j\ge0$, and let
$W=\{w\in V:uB^jw=0\text{ for all }j\ge0\}$. Both spaces are invariant.
In a real basis adapted to $W\subseteq V$ the triple becomes
\begin{equation}\label{eq:flag}
 B=\begin{pmatrix}B_1&E&G\\0&M&K_0\\0&0&B_2\end{pmatrix},\qquad
 u=(0,\alpha,\gamma),\qquad v=(\beta,b,0)^{\mathsf T},
\end{equation}
where the last notation denotes a block column. Empty outer blocks are
omitted. Only $\alpha(zI-M)^{-1}b$ contributes to the transfer. On $V/W$,
the orbit of $b$ spans the space, and $\alpha M^jw=0$ for every $j\ge0$
forces $w=0$. The negative Laurent coefficients of $D H_X=P$ give
$\alpha M^jD(M)b=0$ for every $j\ge0$. Hence $D(M)b=0$ and the middle
block has size at most $d$. Conversely $D$ divides its characteristic
polynomial by coprimality. Its size is $d$ and its characteristic polynomial
is $D$, even if $D$ has repeated roots.

\emph{Separate the hidden modes.}
Perturb only $B_1,B_2$, by arbitrarily small real matrices, so their
eigenvalues are simple, mutually disjoint and disjoint from the roots of
$D$. The excluded conditions are zeros of discriminants and resultants;
their product is not identically zero, as seen on diagonal matrices with
distinct real entries avoiding the roots of $D$. The transfer remains
unchanged by~\eqref{eq:flag}, and strict inequalities in the original
coordinates persist. All hidden eigenvalues therefore lie in $\Omega$.

The block spectra are now disjoint. An upper unitriangular block change
of basis with upper blocks $X_{12},X_{23},X_{13}$ block-diagonalizes the
matrix, leaving its diagonal blocks unchanged. Solve successively
\begin{align*}
 B_1X_{12}-X_{12}M&=-E,&
 MX_{23}-X_{23}B_2&=-K_0,\\
 B_1X_{13}-X_{13}B_2&=-G-EX_{23}.
\end{align*}
Each Sylvester operator is invertible since its eigenvalues are differences
of eigenvalues of the two blocks, as is seen by triangularizing over $\C$.
The row still vanishes on the first block and the column on the last;
their middle components are unchanged. Diagonalize the outer blocks over
$\C$ using conjugate eigenvectors for conjugate roots. In each hidden
coordinate the row and column entries have product zero. If both are zero,
make one nonzero by an arbitrarily small change, respecting conjugation.
The transfer and the value $uv=1$ are unchanged.

Keep these bases fixed. All changes just described after separation can be
made small in the original coordinates, regardless of the condition number
of the chosen basis. Now move the hidden roots independently a little,
respecting conjugation. This gives the stated open family: the transfer
is unchanged and, in the original real coordinates, the row and column
remain positive, the off-diagonal entries positive and $Bv<0$.

\emph{Adjust the numerator and normalize.}
For fixed roots decompose uniquely
\[
 \frac{A(z)}{D(z)F(z)}=\frac{B_A(z)}{D(z)}+\sum_i\frac{r_i}{z-\lambda_i},
 \qquad r_i=\frac{A(\lambda_i)}{D(\lambda_i)F'(\lambda_i)},\qquad \deg B_A<d.
\]
In each hidden coordinate keep its nonzero entry fixed and set its zero
entry to $r_i$ divided by the fixed one. On the middle block change the
row by the unique $w$ satisfying $w\operatorname{adj}(zI-M)b=B_A(z)$;
the orbit argument of Lemma~\ref{lem:row} applies. The changes are real in
physical coordinates by conjugation, continuous in $A$, and zero at $A=0$.
Thus, with primes denoting the resulting real triple, $u',v'>0$,
$B'v'<0$ and all off-diagonal entries of $B'$ are positive for small $A$.

Because $\deg A\le n-2$, the coefficient at $1/z$ gives $u'v'=1$ exactly.
With $J_0=\diag(v')$, use the matrix $J_0^{-1}B'J_0$ and row $u'J_0$.
This restores the right vector $\one$ and gives a strict normalized
realization without changing the fraction or characteristic polynomial.
\end{proof}

\subsection{Integrable observations and conjugate roots}

Let $w_X(t)=ae^{Tt}(-T\one)$ be the density of $X$. If $r>0$ is a right
Perron vector, then $-T\one\ge c r$ for some $c>0$. Since $e^{Tt}$ is
entrywise nonnegative (shift the diagonal before expanding the exponential),
\begin{equation}\label{eq:dom}
 w_X(t)\ge c(ar)e^{\rho t}\qquad(t\ge0).
\end{equation}
In particular $|f_j(t)|e^{\rho t}$ is integrable. Let $g$ be the inverse
Laplace transform of $1/D$. Partial fractions give $|g(t)|\le C e^{\rho t}$:
the rightmost pole is simple and polynomial factors at all other poles are
absorbed by the strict gap in real parts. For $\lambda\in\Omega$ define
\begin{align*}
 G_\lambda(t)&=\int_0^t g(s)e^{\lambda(t-s)}\dd s,&
 G'_\lambda(t)&=g(t)+\lambda G_\lambda(t),\\
 A_j(\lambda)&=-\int_0^\infty f_j(t)G'_\lambda(t)\dd t.
\end{align*}
The transform of $G_\lambda$ is $1/[D(z)(z-\lambda)]$ and $G_\lambda(0)=0$.
On each compact $K\subset\Omega$, $|G_\lambda(t)|\le C e^{\rho t}/\delta$
with $\delta=\rho-\max_K\Real\lambda>0$, and thus
$|G'_\lambda(t)|\le C_K e^{\rho t}$. For each fixed $t$ the integrand is
entire in $\lambda$. The compact bounds, Fubini's theorem and Morera's
theorem show that $A_j$ is holomorphic on $\Omega$, including at any
subdominant root of $D$. It respects conjugation because $g$ and $f_j$
are real. No additional exponential moment is needed.

\begin{lemma}\label{lem:rank}
Let $v:\Omega\to\C^{k-1}$ be holomorphic and respect conjugation. In any
open family as in Lemma~\ref{lem:movable}, one can choose a tuple with a
dependence $\sum_i c_i v(\lambda_i)=0$ such that all $c_i\ne0$ and paired
coefficients are conjugates, with real coefficients for real roots.
\end{lemma}
\begin{proof}
Let $r$ be the complex dimension spanned by all values of $v$. For each
position $i$, choose $r$ of the other $k-1$ positions. Some $r$-row minor
on those columns is not identically zero on $\Omega^k$: assign independent
values at the chosen positions. The product of the $k$ minors is not
identically zero on this connected domain (use the empty minor $1$ if
$r=0$). It cannot vanish on the whole prescribed real parameter family.
Indeed, the parametrization by real coordinates and conjugate pairs
$(x+iy,x-iy)$ complexifies to an invertible complex linear transformation.
Vanishing on a real open box would imply vanishing on a complex polydisc
by the one-variable identity theorem in successive coordinates, hence on
the whole domain. Choose a tuple where the product is nonzero.

Deleting any column now leaves rank $r$. Thus each coordinate is nonzero
somewhere on the complex kernel. The kernel is invariant under conjugation
followed by the pairing permutation, an antilinear involution $J$. Every
kernel vector is a sum of a fixed vector and $i$ times a fixed vector, by
taking $(c+Jc)/2$ and $(c-Jc)/(2i)$. No coordinate vanishes identically
on the real fixed space. A finite union of proper real linear subspaces
cannot cover it, so a fixed vector avoiding all coordinate zeros exists.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Assume~\eqref{eq:bound}. Apply Lemma~\ref{lem:rank} with $h=k-\ell-1$ and
\[
 v(\lambda)=(A_1(\lambda),\ldots,A_\ell(\lambda),
                    (\lambda^j)_{0\le j<h}).
\]
Form $F,R$ as in~\eqref{eq:res} with $\lambda_i$ in place of $x_i$.
Conjugation makes them real. The same expansion and evaluation yield
$\deg R\le\ell$ and $R(\lambda_i)\ne0$ for every $i$. By
Lemma~\ref{lem:movable}, $(PF+uR)/(DF)$ is strictly realizable at order $n$
for small real $u$. For small nonzero $u$ it is reduced and has the
required jets by the argument of Section~\ref{sec:real}.

Uniqueness of the Laplace transform of continuous functions of exponential
order gives $S_Y-S_X=u\sum_i c_iG_{\lambda_i}$. Differentiating gives
$w_Y-w_X=-u\sum_i c_iG'_{\lambda_i}$. By~\eqref{eq:dom} and the compact
bounds, $|w_Y-w_X|\le C'|u|w_X$. Hence each observation remains absolutely
integrable and the difference of its expectations is exactly
$u\sum_i c_i A_j(\lambda_i)=0$. Also $\TV(\Law(X),\Law(Y))\le C'|u|$.
Taking $|u|$ sufficiently small proves (1); $(1)\Rightarrow(2)$ is immediate.
\end{proof}

\section{Scope of machine verification}\label{sec:lean}

The namespace \texttt{PhaseCutoff.Pole} contains the formal results. For a strict
input with a monic resolvent representation, the theorem \texttt{necessary}
in \texttt{PhasePoleNecessary.lean} proves both obstructions without a full-degree
assumption. In \texttt{PhasePoleExact.lean},
\texttt{approx\_iff} and \texttt{universal\_iff} prove the equivalences
of Theorem~\ref{th:main} when $m=d$, with and without proximity respectively.
The theorem \texttt{approx\_iff\_of\_representative} also covers a redundant
input when another strict realization of degree and order $d$ is supplied.
The general sufficiency proof of Section~\ref{sec:hidden} is a mathematical
proof only; the Lean equivalence does not remove that additional hypothesis.

The formal model defines laws via their distribution functions and uses
Lebesgue integrals against these measures. The observations are functions
on $\R$ indexed by a finite type, with their values below zero irrelevant.
The predicate \texttt{Matches} requires a uniform bound $\delta<\varepsilon$
on all Borel event discrepancies, not just convergence of transforms.
The formal proof uses affine polynomial expansions and the survival power
series to establish the mixture identity. Its realization argument can
use simultaneous coefficient perturbations specialized to a fixed denominator.
The archive includes the toolchain and library pins, the required sources
and a verification script. See \texttt{anc/index.json} for the commands.

\paragraph{Methodology.}
OpenAI Codex (GPT-5 family), including parallel agents, performed most of
the mathematical development, proof checking, literature searches, drafting,
revision, Lean formalization and preparation of reproducibility scripts.
The work has not been checked by a human. Lean checked the formal statements
identified above. These checks do not certify originality.

\end{document}